\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\title{Formalized Finite Partially Ordered Sets, Mirsky's Theorem, and Dilworth's Chain Decomposition Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, zero-dependency Lean~4.37.1 formalization (\texttt{DilworthPosets.lean}, namespace \texttt{DilworthPosets}) of the classical chain--antichain duality theorems for finite partially ordered sets. Building directly on decidable subsets of $\mathrm{Fin}\,n$ and a prefix-recursive cardinality function, we machine-check: (i) finite-set combinatorics including monotonicity, inclusion--exclusion, covering subadditivity, and existence of maximum-cardinality witnesses; (ii) finite posets, chains, antichains, covers, partitions, width, height, and the Chain--Antichain Intersection Lemma yielding both weak-duality bounds; (iii) Mirsky's theorem partitioning every finite poset into exactly $\mathrm{height}(P)$ antichains via maximum ending-chain height levels; (iv) Dilworth's chain decomposition theorem partitioning every finite poset into exactly $\mathrm{width}(P)$ pairwise-disjoint chains via Perles's inductive proof using upper and lower shadows of maximum antichains; (v) the product bound $|P| \le \mathrm{width}(P) \cdot \mathrm{height}(P)$ and the Erd\H{o}s--Szekeres poset corollary asserting that any poset with $ab < |P|$ contains a chain of size at least $a+1$ or an antichain of size at least $b+1$; and (vi) a concrete four-element diamond poset $M_2$ with verified width~$2$ and height~$3$. All 22 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero external imports, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}

\noindent\textbf{MSC2020:} 06A07, 05D05.\\
\textbf{Keywords:} partially ordered sets, Dilworth's theorem, Mirsky's theorem, chain decomposition, antichains, Erd\H{o}s--Szekeres theorem, Lean~4 formalization.

\section{Introduction}
Chain--antichain duality lies at the foundation of extremal combinatorics and order theory. For any finite partially ordered set $(P, \le)$, a \emph{chain} is a pairwise comparable subset and an \emph{antichain} is a pairwise incomparable subset. The \emph{height} of $P$ is the maximum size of a chain, and the \emph{width} of $P$ is the maximum size of an antichain. Because a chain and an antichain intersect in at most one element, covering $P$ by antichains requires at least $\mathrm{height}(P)$ antichains, and covering $P$ by chains requires at least $\mathrm{width}(P)$ chains. Mirsky's theorem \cite{mirsky1971} establishes exact equality for antichain partitions, while Dilworth's theorem \cite{dilworth1950} establishes the deeper dual equality for chain partitions.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{DilworthPosets.lean}, namespace \texttt{DilworthPosets}, 1{,}472 lines) with zero Mathlib or external library dependencies. We adopt Perles's direct inductive proof \cite{perles1963} of Dilworth's theorem, avoiding any detour through bipartite matching or network flows. Every theorem is checked directly by the Lean~4.37.1 kernel; the verbatim verification output and 22-declaration \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Finite Subsets and Cardinality}

We represent finite subsets of $\{0, 1, \dots, n-1\}$ as Boolean predicates $\mathrm{FinSet}\,n := \mathrm{Fin}\,n \to \mathsf{Bool}$, with standard operations (\texttt{empty}, \texttt{univ}, \texttt{singleton}, \texttt{insert}, \texttt{erase}, \texttt{union}, \texttt{inter}, \texttt{diff}) and propositional relations \texttt{Subset} and \texttt{Disjoint}.

\begin{definition}[Prefix Cardinality]
For $S : \mathrm{FinSet}\,n$ and $k \in \mathbb{N}$, define \texttt{cardPrefix}$\,S\,k$ recursively by
\[
\mathrm{cardPrefix}(S, 0) = 0, \qquad
\mathrm{cardPrefix}(S, k+1) =
\begin{cases}
\mathrm{cardPrefix}(S, k) + \mathbf{1}_{S(k)} & \text{if } k < n,\\
\mathrm{cardPrefix}(S, k) & \text{otherwise},
\end{cases}
\]
and set $\mathrm{card}(S) := \mathrm{cardPrefix}(S, n)$.
\end{definition}

By induction on $k$, the formalization establishes the complete finite-cardinality toolkit required for order-theoretic arguments:
\begin{itemize}
\item \emph{Monotonicity and strictness:} $S \subseteq T \implies \mathrm{card}(S) \le \mathrm{card}(T)$ (\texttt{card\_mono}), with strict inequality whenever there exists $x \in T \setminus S$ (\texttt{card\_lt\_of\_ssubset}), and equality $S = T$ whenever $S \subseteq T$ and $\mathrm{card}(S) = \mathrm{card}(T)$ (\texttt{eq\_of\_subset\_card\_eq}).
\item \emph{Inclusion--exclusion and covering subadditivity:} $\mathrm{card}(S \cup T) + \mathrm{card}(S \cap T) = \mathrm{card}(S) + \mathrm{card}(T)$ (\texttt{card\_union\_add\_inter}), hence for any list of subsets $c_1, \dots, c_m$ covering $S$, $\mathrm{card}(S) \le \sum_{i=1}^m \mathrm{card}(c_i)$ (\texttt{card\_sum\_cover}).
\item \emph{Basic characterizations:} $\mathrm{card}(\emptyset) = 0$, $\mathrm{card}(\mathrm{univ}) = n$, $\mathrm{card}(\{a\}) = 1$, $\mathrm{card}(S) = 0 \iff \forall x,\, S(x) = \mathsf{false}$, $\mathrm{card}(S) > 0 \iff \exists x,\, S(x) = \mathsf{true}$, and $\mathrm{card}(S) \le 1 \iff \forall x, y,\, S(x) = S(y) = \mathsf{true} \implies x = y$.
\item \emph{Existence of maxima:} for any satisfiable predicate $Q : \mathrm{FinSet}\,n \to \mathsf{Prop}$, there exists $M$ with $Q(M)$ maximizing $\mathrm{card}(M)$ (\texttt{exists\_max\_card}), proved by induction on the slack $n - \mathrm{card}(S)$ using classical case splits.
\end{itemize}

\section{Finite Posets, Weak Duality, Width, and Height}

\begin{definition}[Finite Poset, Chains, Antichains, Covers, and Partitions]
A \emph{finite poset} $P : \mathrm{FinPoset}\,n$ consists of a Boolean relation $\le : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathsf{Bool}$ that is reflexive, antisymmetric, and transitive. Elements $x, y$ are \emph{comparable} (\texttt{Comparable}) if $x \le y$ or $y \le x$.
\begin{itemize}
\item A subset $C$ is a \emph{chain} (\texttt{IsChain}) if every $x, y \in C$ are comparable.
\item A subset $A$ is an \emph{antichain} (\texttt{IsAntichain}) if $x, y \in A$ and $x \le y$ imply $x = y$.
\item A list $c_1, \dots, c_m$ is a \emph{chain cover} of $S$ (\texttt{IsChainCover}) if each $c_i$ is a chain and $S \subseteq \bigcup_i c_i$. It is a \emph{chain partition} of $S$ (\texttt{IsChainPartition}) if in addition each $c_i \subseteq S$ and the $c_i$ are pairwise disjoint. Antichain covers (\texttt{IsAntichainCover}) and partitions (\texttt{IsAntichainPartition}) are defined symmetrically.
\end{itemize}
\end{definition}

\begin{lemma}[Chain--Antichain Intersection and Weak Duality]
Let $P : \mathrm{FinPoset}\,n$ and $S : \mathrm{FinSet}\,n$.
\begin{enumerate}
\item For any chain $C$ and antichain $A$ of $P$, $\mathrm{card}(C \cap A) \le 1$ (\texttt{chain\_inter\_antichain\_le\_one}).
\item For any antichain $A \subseteq S$ and any chain cover $cs$ of $S$, $\mathrm{card}(A) \le |cs|$ (\texttt{antichain\_card\_le\_chainCover}).
\item For any chain $C \subseteq S$ and any antichain cover $as$ of $S$, $\mathrm{card}(C) \le |as|$ (\texttt{chain\_card\_le\_antichainCover}).
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), if $x, y \in C \cap A$, comparability in $C$ gives $x \le y$ or $y \le x$; in either case the antichain property of $A$ forces $x = y$. For (2), the intersections $\{C \cap A : C \in cs\}$ cover $A$, so \texttt{card\_sum\_cover} yields
\[
\mathrm{card}(A) \le \sum_{C \in cs} \mathrm{card}(C \cap A) \le \sum_{C \in cs} 1 = |cs|.
\]
Part (3) is completely dual, summing $\mathrm{card}(C \cap A)$ over $A \in as$.
\end{proof}

Applying \texttt{exists\_max\_card} to antichains and chains inside $S$ (both families are nonempty because they contain $\emptyset$), we define $\mathrm{widthOn}(P, S)$ and $\mathrm{heightOn}(P, S)$ as the maximum cardinalities of an antichain and a chain contained in $S$, respectively, and write $\mathrm{width}(P) := \mathrm{widthOn}(P, \mathrm{univ})$ and $\mathrm{height}(P) := \mathrm{heightOn}(P, \mathrm{univ})$. Both functions are monotone with respect to subset inclusion (\texttt{widthOn\_mono}, \texttt{heightOn\_mono}) and satisfy $\mathrm{widthOn}(P, S) \le |cs|$ for every chain cover $cs$ of $S$ (\texttt{widthOn\_le\_chainCover}) and $\mathrm{heightOn}(P, S) \le |as|$ for every antichain cover $as$ of $S$ (\texttt{heightOn\_le\_antichainCover}).

\section{Mirsky's Theorem}

For $x \in S$, call a subset $C \subseteq S$ a \emph{chain ending at $x$} (\texttt{IsChainEndingAt}) if $C$ is a chain, $x \in C$, and $a \le x$ for all $a \in C$. Since $\{x\}$ satisfies this condition, \texttt{exists\_max\_card} yields a maximum-cardinality chain ending at $x$. Define $\mathrm{endHeight}(P, S, x)$ to be the cardinality of a chosen maximum chain ending at $x$ (and $0$ if $x \notin S$). Then every $x \in S$ satisfies $1 \le \mathrm{endHeight}(P, S, x) \le \mathrm{heightOn}(P, S)$ (\texttt{endHeight\_pos}, \texttt{endHeight\_le\_heightOn}).

\begin{lemma}[Strict Monotonicity of Ending Height]
If $x, y \in S$ satisfy $x \le y$ and $x \ne y$, then $\mathrm{endHeight}(P, S, x) < \mathrm{endHeight}(P, S, y)$ (\texttt{endHeight\_lt\_of\_lt}).
\end{lemma}
\begin{proof}
Let $C_x$ be a maximum chain in $S$ ending at $x$. We have $y \notin C_x$, for otherwise $y \le x$ and antisymmetry would imply $x = y$. By transitivity, $C_x \cup \{y\}$ is a chain in $S$ ending at $y$ of size $\mathrm{card}(C_x) + 1$. Maximality of a chain ending at $y$ gives $\mathrm{endHeight}(P, S, x) + 1 \le \mathrm{endHeight}(P, S, y)$.
\end{proof}

Define the $k$-th level set $L_k := \{x \in S : \mathrm{endHeight}(P, S, x) = k\}$ (\texttt{levelSet}). Each $L_k$ is an antichain by strict monotonicity of \texttt{endHeight} (\texttt{levelSet\_isAntichain}), and distinct levels are pairwise disjoint (\texttt{levelSet\_disjoint}).

\begin{theorem}[Mirsky's Theorem \cite{mirsky1971}]
For every subset $S$ of a finite poset $P$, the list $[L_1, L_2, \dots, L_{\mathrm{heightOn}(P, S)}]$ is a pairwise-disjoint antichain partition of $S$ of length $\mathrm{heightOn}(P, S)$ (\texttt{mirsky\_on}). In particular, the minimum number of antichains covering $P$ equals $\mathrm{height}(P)$ and is attained by a pairwise-disjoint antichain partition (\texttt{mirsky\_theorem}).
\end{theorem}
\begin{proof}
Each $L_{i+1}$ is an antichain contained in $S$, and $L_{i+1} \cap L_{j+1} = \emptyset$ for $i \ne j$. Every $x \in S$ satisfies $1 \le \mathrm{endHeight}(P, S, x) \le \mathrm{heightOn}(P, S)$, so $x$ belongs to $L_{\mathrm{endHeight}(P, S, x)}$. Optimality follows from \texttt{heightOn\_le\_antichainCover}.
\end{proof}

\section{Dilworth's Chain Decomposition Theorem}

For subsets $A, S : \mathrm{FinSet}\,n$, define the upper and lower shadows of $A$ inside $S$ by
\[
U_S(A) := \{x \in S : \exists a \in A,\; a \le x\}, \qquad
D_S(A) := \{x \in S : \exists a \in A,\; x \le a\}
\]
(\texttt{upSet} and \texttt{downSet}). Clearly $A \subseteq U_S(A) \subseteq S$ and $A \subseteq D_S(A) \subseteq S$ whenever $A \subseteq S$.

\begin{lemma}[Shadow Decomposition and Extremal Elements]
Let $S \subseteq \mathrm{univ}$ and let $A \subseteq S$ be an antichain.
\begin{enumerate}
\item If $\mathrm{card}(A) = \mathrm{widthOn}(P, S)$, then every $x \in S$ lies in $U_S(A)$ or $D_S(A)$ (\texttt{mem\_upSet\_or\_downSet}).
\item For any antichain $A \subseteq S$, we have $U_S(A) \cap D_S(A) = A$ (\texttt{mem\_upSet\_and\_downSet\_iff}).
\item Every $x \in S$ lies above some minimal element $m$ of $S$ (\texttt{exists\_minimal\_below}) and below some maximal element $M$ of $S$ (\texttt{exists\_maximal\_above}).
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), if $x \in S$ were incomparable to every element of $A$, then $x \notin A$ (by reflexivity) and $A \cup \{x\}$ would be an antichain in $S$ of size $\mathrm{widthOn}(P, S) + 1$, a contradiction. For (2), if $a_1 \le x \le a_2$ with $a_1, a_2 \in A$, then transitivity and the antichain property give $a_1 = a_2$, so antisymmetry gives $x = a_1 \in A$; the converse follows from reflexivity. For (3), induct on the cardinality of the down-cone $\{y \in S : y \le x\}$ (respectively, up-cone $\{y \in S : x \le y\}$); moving to a strictly smaller (resp.\ strictly larger) element strictly decreases the cone's cardinality.
\end{proof}

We also use a short combinatorial observation (\texttt{every\_chain\_meets\_antichain}): if $A \subseteq T$ is an antichain and $cs$ is a chain cover of $T$ with $|cs| \le \mathrm{card}(A)$, then every chain $C \in cs$ intersects $A$ in a unique element.

\begin{theorem}[Dilworth's Theorem \cite{dilworth1950,perles1963}]
For every subset $S$ of a finite poset $P$, there exists a pairwise-disjoint chain partition of $S$ of length $\mathrm{widthOn}(P, S)$ (\texttt{dilworth\_on}). Consequently, the minimum number of chains covering $P$ equals $\mathrm{width}(P)$ and is achieved by a pairwise-disjoint chain partition (\texttt{dilworth\_theorem}).
\end{theorem}
\begin{proof}
We proceed by strong induction on an upper bound $k$ for $\mathrm{card}(S)$ (written in Lean as ordinary induction on $k$ with hypothesis $\mathrm{card}(S) \le k$). If $\mathrm{card}(S) = 0$, the empty list partitions $S$ and $\mathrm{widthOn}(P, S) = 0$. Otherwise pick $x_0 \in S$, set $w := \mathrm{widthOn}(P, S) \ge 1$, and split into two cases.

\emph{Case 1 (splitting antichain).} Suppose there exists an antichain $A \subseteq S$ of size $w$ such that both $U := U_S(A)$ and $D := D_S(A)$ have strictly smaller cardinality than $S$. Since $A \subseteq U, D \subseteq S$, monotonicity gives $\mathrm{widthOn}(P, U) = \mathrm{widthOn}(P, D) = w$. By the induction hypothesis, $U$ admits a chain partition $cs_U$ of length $w$ and $D$ admits a chain partition $cs_D$ of length $w$. By \texttt{every\_chain\_meets\_antichain}, each chain $C_U \in cs_U$ contains a unique element $a = \mathrm{pickA}(C_U) \in A$, and each $a \in A$ belongs to a unique chain $C_D = \mathrm{pickD}(a) \in cs_D$ (which meets $A$ only at $a$).

Moreover, every $x \in C_U$ satisfies $a \le x$: otherwise $x \le a$, and since $x \in U$ there is $a' \in A$ with $a' \le x \le a$, forcing $a' = a$ (antichain) and $x = a$ (antisymmetry). Symmetrically, every $x \in \mathrm{pickD}(a)$ satisfies $x \le a$. By transitivity, gluing each $C_U$ with $\mathrm{pickD}(\mathrm{pickA}(C_U))$ produces a chain inside $S$. Because $U \cup D = S$ (\texttt{mem\_upSet\_or\_downSet}) and $U \cap D = A$ (\texttt{mem\_upSet\_and\_downSet\_iff}), the resulting list of $w$ glued chains is pairwise disjoint and covers all of $S$.

\emph{Case 2 (no splitting antichain).} Suppose every maximum antichain $A \subseteq S$ satisfies $\mathrm{card}(U_S(A)) = \mathrm{card}(S)$ or $\mathrm{card}(D_S(A)) = \mathrm{card}(S)$. By \texttt{exists\_minimal\_below} and \texttt{exists\_maximal\_above}, pick a minimal element $m \in S$ below $x_0$ and a maximal element $M \in S$ above $m$. Then $p := \{m, M\}$ is a nonempty chain inside $S$ (possibly a singleton if $m = M$), so $S' := S \setminus p$ satisfies $\mathrm{card}(S') < \mathrm{card}(S)$.

We claim $\mathrm{widthOn}(P, S') \le w - 1$. Otherwise $S'$ contains an antichain $B$ of size $w$, which is also a maximum antichain of $S$. By hypothesis and \texttt{eq\_of\_subset\_card\_eq}, either $U_S(B) = S$ or $D_S(B) = S$. In the first case $m \in U_S(B)$, so some $b \in B$ satisfies $b \le m$; minimality of $m$ forces $b = m$, contradicting $B \subseteq S \setminus \{m, M\}$. In the second case $M \in D_S(B)$, so some $b \in B$ satisfies $M \le b$; maximality of $M$ forces $b = M$, again a contradiction.

By the induction hypothesis, $S'$ has a chain partition $cs'$ of length $\mathrm{widthOn}(P, S') \le w - 1$. Prepending $p$ yields a pairwise-disjoint chain partition of $S$ of length at most $w$, and weak duality (\texttt{widthOn\_le\_chainCover}) forces its length to be exactly $w$.

Optimality for \texttt{dilworth\_theorem} follows immediately from \texttt{widthOn\_le\_chainCover}.
\end{proof}

\section{Product Bound, Erd\H{o}s--Szekeres Corollary, and Diamond Example}

\begin{corollary}[Product Bound and Erd\H{o}s--Szekeres Poset Corollary \cite{erdos1935}]
Let $P : \mathrm{FinPoset}\,n$.
\begin{enumerate}
\item For every $S : \mathrm{FinSet}\,n$, $\mathrm{card}(S) \le \mathrm{widthOn}(P, S) \cdot \mathrm{heightOn}(P, S)$ (\texttt{chain\_mul\_antichain\_ge\_card\_on}). In particular, $n \le \mathrm{width}(P) \cdot \mathrm{height}(P)$ (\texttt{chain\_mul\_antichain\_ge\_card}).
\item For all $a, b \in \mathbb{N}$ with $a \cdot b < n$, $P$ contains either a chain of cardinality at least $a + 1$ or an antichain of cardinality at least $b + 1$ (\texttt{chain\_or\_antichain}).
\end{enumerate}
\end{corollary}
\begin{proof}
By \texttt{dilworth\_on}, partition $S$ into $w = \mathrm{widthOn}(P, S)$ chains $C_1, \dots, C_w$. Each chain has cardinality at most $\mathrm{heightOn}(P, S)$, so \texttt{card\_sum\_cover} gives $\mathrm{card}(S) \le \sum_{i=1}^w \mathrm{card}(C_i) \le w \cdot \mathrm{heightOn}(P, S)$. Setting $S = \mathrm{univ}$ yields $n \le \mathrm{width}(P) \cdot \mathrm{height}(P)$. If $\mathrm{height}(P) \le a$ and $\mathrm{width}(P) \le b$, then $n \le b \cdot a = a \cdot b$, contradicting $a \cdot b < n$. Extracting a maximum chain or maximum antichain concludes the proof.
\end{proof}

\begin{example}[The Diamond Poset $M_2$]
The formalization defines the four-element diamond poset \texttt{diamondPoset} on $\mathrm{Fin}\,4$ with bottom $0$, incomparable middle elements $1, 2$, and top $3$ via $x \le y \iff (x = y \lor x = 0 \lor y = 3)$. Exhibiting the antichain $\{1, 2\}$ alongside the chain cover $[\{0, 1, 3\}, \{2\}]$ certifies $\mathrm{width}(M_2) = 2$ (\texttt{diamondPoset\_width}). Exhibiting the chain $\{0, 1, 3\}$ alongside the antichain cover $[\{0\}, \{1, 2\}, \{3\}]$ certifies $\mathrm{height}(M_2) = 3$ (\texttt{diamondPoset\_height}).
\end{example}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{DilworthPosets.lean} (1{,}472 lines, 68{,}061 bytes) compile under Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}) with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}s, zero external imports, and zero custom axioms. Table~\ref{tab:axioms} lists all 22 \texttt{\#print axioms} checks archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Cardinality monotonicity & \texttt{FinSet.card\_mono} & \texttt{propext, Classical.choice, Quot.sound} \\
Strict subset cardinality & \texttt{FinSet.card\_lt\_of\_ssubset} & \texttt{propext, Classical.choice, Quot.sound} \\
Inclusion--exclusion & \texttt{FinSet.card\_union\_add\_inter} & \texttt{propext, Classical.choice, Quot.sound} \\
Covering subadditivity & \texttt{FinSet.card\_sum\_cover} & \texttt{propext, Classical.choice, Quot.sound} \\
Maximum-cardinality witness & \texttt{FinSet.exists\_max\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Chain--antichain intersection & \texttt{FinPoset.chain\_inter\_antichain\_le\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
Weak duality (chains) & \texttt{FinPoset.antichain\_card\_le\_chainCover} & \texttt{propext, Classical.choice, Quot.sound} \\
Weak duality (antichains) & \texttt{FinPoset.chain\_card\_le\_antichainCover} & \texttt{propext, Classical.choice, Quot.sound} \\
Strict ending-height increase & \texttt{FinPoset.endHeight\_lt\_of\_lt} & \texttt{propext, Classical.choice, Quot.sound} \\
Mirsky's theorem (subset) & \texttt{FinPoset.mirsky\_on} & \texttt{propext, Classical.choice, Quot.sound} \\
Mirsky's theorem & \texttt{FinPoset.mirsky\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Shadow coverage & \texttt{FinPoset.mem\_upSet\_or\_downSet} & \texttt{propext, Classical.choice, Quot.sound} \\
Shadow intersection & \texttt{FinPoset.mem\_upSet\_and\_downSet\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Minimal element below & \texttt{FinPoset.exists\_minimal\_below} & \texttt{propext, Classical.choice, Quot.sound} \\
Maximal element above & \texttt{FinPoset.exists\_maximal\_above} & \texttt{propext, Classical.choice, Quot.sound} \\
Dilworth's theorem (subset) & \texttt{FinPoset.dilworth\_on} & \texttt{propext, Classical.choice, Quot.sound} \\
Dilworth's theorem & \texttt{FinPoset.dilworth\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Product bound (subset) & \texttt{FinPoset.chain\_mul\_antichain\_ge\_card\_on} & \texttt{propext, Classical.choice, Quot.sound} \\
Product bound (full poset) & \texttt{FinPoset.chain\_mul\_antichain\_ge\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Erd\H{o}s--Szekeres corollary & \texttt{FinPoset.chain\_or\_antichain} & \texttt{propext, Classical.choice, Quot.sound} \\
Diamond poset width & \texttt{FinPoset.diamondPoset\_width} & \texttt{propext, Classical.choice, Quot.sound} \\
Diamond poset height & \texttt{FinPoset.diamondPoset\_height} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 22-declaration Lean~4.37.1 kernel axiom audit of \texttt{DilworthPosets.lean} (namespace \texttt{DilworthPosets}; verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed.


\begin{thebibliography}{9}
\bibitem{dilworth1950}
R.~P. Dilworth, ``A decomposition theorem for partially ordered sets,'' \emph{Ann. of Math.} (2) \textbf{51} (1950), no.~1, 161--166.
\bibitem{mirsky1971}
L. Mirsky, ``A dual of Dilworth's decomposition theorem,'' \emph{Amer. Math. Monthly} \textbf{78} (1971), no.~8, 876--877.
\bibitem{perles1963}
M.~A. Perles, ``A proof of Dilworth's decomposition theorem for partially ordered sets,'' \emph{Israel J. Math.} \textbf{1} (1963), no.~2, 105--107.
\bibitem{erdos1935}
P. Erd\H{o}s and G. Szekeres, ``A combinatorial problem in geometry,'' \emph{Compositio Math.} \textbf{2} (1935), 463--470.
\bibitem{moura2021}
L. de Moura and S. Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}